\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs,array,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Z}{\mathbb Z}

\newcommand{\subsets}[2]{\binom{#1}{#2}}
\newcommand{\binrow}[1]{\texttt{#1}}
\newcommand{\smallmatrixblock}[9]{%
  \begin{minipage}[t]{.195\textwidth}\centering
  $#1$\par\vspace{2pt}
  $\left(\begin{array}{@{}c@{}}
  \binrow{#2}\\\binrow{#3}\\\binrow{#4}\\\binrow{#5}\\
  \binrow{#6}\\\binrow{#7}\\\binrow{#8}\\\binrow{#9}
  \end{array}\right)$
  \end{minipage}}
\title[The Zarankiewicz number $z(13,15;3,4)$]{The Zarankiewicz number $z(13,15;3,4)$}
\author[W. Howe]{Will Howe}
\email{howew@purdue.edu}
\author[G. Huffman]{Grant Huffman}
\email{huffma97@purdue.edu}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\email{jenwin@purdue.edu}
\author[L. Kruer]{Liam Kruer}
\email{kruerl@purdue.edu}
\date{November 9, 2026}
\subjclass[2020]{05C35, 05B20, 05C50}
\keywords{Zarankiewicz number, forbidden submatrix, extremal bipartite graph, computer-assisted proof}
\begin{document}
\begin{abstract}
We establish $z(13,15;3,4)=114$: a $13\times15$ binary matrix with $115$ ones necessarily
contains an all-one submatrix on three rows and four columns. The lower bound is attained by
a previously published construction of Rosero. For the upper bound, we exclude dense eight-row
column neighborhoods by a finite classification and a complete extension check. The resulting
local inequality reduces a hypothetical counterexample to $6{,}019$ pairs of degree sequences. Each
pair is excluded by an exact integer certificate for a system of neighborhood-type equations.
The proof is computer-assisted; its mathematical reductions, finite search domains, classification
representatives, and certificate conditions are given explicitly.
\end{abstract}
\maketitle

\section{Statement and notation}
Place dots at intersections of thirteen horizontal rows and fifteen vertical columns. Require
that every choice of three rows and four columns leaves at least one of their twelve intersections
empty. How many dots can be placed? We prove that the answer is $114$.

For positive integers $m,n,s,t$, let $z(m,n;s,t)$ denote the largest number of ones in an $m\times
n$ binary matrix that contains no all-one submatrix on $s$ distinct rows and $t$ distinct columns.
The selected rows and columns need not be consecutive. The order of the two parts matters:
throughout this paper the forbidden submatrix has \emph{three rows and four columns}.

\begin{theorem}\label{thm:main}
The exact value of the oriented Zarankiewicz number is
\[
z(13,15;3,4)=114.
\]
\end{theorem}

The general matrix problem appears in Guy's treatment of the Zarankiewicz problem~\cite{guy}. In
the notation of OEIS A006625~\cite{oeis}, Theorem~\ref{thm:main} gives $a(13)=115$. The construction establishing
the lower bound is due to Rosero~\cite{rosero}; the upper bound is the result proved here.

If $A$ is a binary matrix, write $|A|$ for its number of ones and $A_i\subseteq[n]$ for the support of its $i$th
row, where $[n]=\{1,\ldots,n\}$. The avoidance condition is equivalent to
\begin{equation}
|A_i\cap A_j\cap A_k|\leq3\qquad(i,j,k\text{ distinct}).\label{eq:avoid}
\end{equation}
Two matrices are equivalent if one is obtained from the other by independent row and column
permutations. This equivalence preserves all avoidance and extension questions considered below.

A superscript in a degree sequence indicates multiplicity; for example, $(8^7,7)$ means seven entries
equal to eight and one entry equal to seven.

The proof has two finite components. First, a classification of $8\times14$ matrices with $63$ ones,
together with extension checks, improves one local neighborhood bound from $64$ to $62$. Second,
exact linear infeasibility certificates exclude every remaining pair of global degree sequences. These
computations enter as explicit finite lemmas; the surrounding implications are proved below.

\clearpage
\section{A construction with 114 ones}
The following matrix is Rosero's $114$-one construction~\cite{rosero}:
\begin{equation}
A_0=\left(\begin{array}{c}
\binrow{011010110001111}\\
\binrow{101101111001100}\\
\binrow{010100101111110}\\
\binrow{101110000111101}\\
\binrow{100010110010100}\\
\binrow{111100111010001}\\
\binrow{011101001101011}\\
\binrow{110001011011101}\\
\binrow{111011100111000}\\
\binrow{000111110011011}\\
\binrow{110111100100101}\\
\binrow{011111010010110}\\
\binrow{001001101110111}
\end{array}\right).\label{eq:witness}
\end{equation}
Here each string is one row and its digits are the matrix entries in column order. Twelve rows
have weight nine and one has weight six, so $|A_0|=12\cdot9+6=114$. Direct intersection of the
$\binom{13}{3}=286$ triples of displayed rows gives
\[
\#\{\{i,j,k\}:|A_{0,i}\cap A_{0,j}\cap A_{0,k}|=r\}
=\begin{cases}
11,&r=0,\\
0,&r=1,\\
72,&r=2,\\
203,&r=3.
\end{cases}
\]
Consequently $A_0$ satisfies~\eqref{eq:avoid}, proving $z(13,15;3,4)\geq114$.

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=.55cm,y=-.55cm]
\foreach \r in {0,...,12}{\foreach \c in {0,...,14}{\draw[gray!55,line width=.25pt] (\c,\r) circle[radius=.045cm];}}
\fill (1,0) circle[radius=.06cm];
\fill (2,0) circle[radius=.06cm];
\fill (4,0) circle[radius=.06cm];
\fill (6,0) circle[radius=.06cm];
\fill (7,0) circle[radius=.06cm];
\fill (11,0) circle[radius=.06cm];
\fill (12,0) circle[radius=.06cm];
\fill (13,0) circle[radius=.06cm];
\fill (14,0) circle[radius=.06cm];
\fill (0,1) circle[radius=.06cm];
\fill (2,1) circle[radius=.06cm];
\fill (3,1) circle[radius=.06cm];
\fill (5,1) circle[radius=.06cm];
\fill (6,1) circle[radius=.06cm];
\fill (7,1) circle[radius=.06cm];
\fill (8,1) circle[radius=.06cm];
\fill (11,1) circle[radius=.06cm];
\fill (12,1) circle[radius=.06cm];
\fill (1,2) circle[radius=.06cm];
\fill (3,2) circle[radius=.06cm];
\fill (6,2) circle[radius=.06cm];
\fill (8,2) circle[radius=.06cm];
\fill (9,2) circle[radius=.06cm];
\fill (10,2) circle[radius=.06cm];
\fill (11,2) circle[radius=.06cm];
\fill (12,2) circle[radius=.06cm];
\fill (13,2) circle[radius=.06cm];
\fill (0,3) circle[radius=.06cm];
\fill (2,3) circle[radius=.06cm];
\fill (3,3) circle[radius=.06cm];
\fill (4,3) circle[radius=.06cm];
\fill (9,3) circle[radius=.06cm];
\fill (10,3) circle[radius=.06cm];
\fill (11,3) circle[radius=.06cm];
\fill (12,3) circle[radius=.06cm];
\fill (14,3) circle[radius=.06cm];
\fill (0,4) circle[radius=.06cm];
\fill (4,4) circle[radius=.06cm];
\fill (6,4) circle[radius=.06cm];
\fill (7,4) circle[radius=.06cm];
\fill (10,4) circle[radius=.06cm];
\fill (12,4) circle[radius=.06cm];
\fill (0,5) circle[radius=.06cm];
\fill (1,5) circle[radius=.06cm];
\fill (2,5) circle[radius=.06cm];
\fill (3,5) circle[radius=.06cm];
\fill (6,5) circle[radius=.06cm];
\fill (7,5) circle[radius=.06cm];
\fill (8,5) circle[radius=.06cm];
\fill (10,5) circle[radius=.06cm];
\fill (14,5) circle[radius=.06cm];
\fill (1,6) circle[radius=.06cm];
\fill (2,6) circle[radius=.06cm];
\fill (3,6) circle[radius=.06cm];
\fill (5,6) circle[radius=.06cm];
\fill (8,6) circle[radius=.06cm];
\fill (9,6) circle[radius=.06cm];
\fill (11,6) circle[radius=.06cm];
\fill (13,6) circle[radius=.06cm];
\fill (14,6) circle[radius=.06cm];
\fill (0,7) circle[radius=.06cm];
\fill (1,7) circle[radius=.06cm];
\fill (5,7) circle[radius=.06cm];
\fill (7,7) circle[radius=.06cm];
\fill (8,7) circle[radius=.06cm];
\fill (10,7) circle[radius=.06cm];
\fill (11,7) circle[radius=.06cm];
\fill (12,7) circle[radius=.06cm];
\fill (14,7) circle[radius=.06cm];
\fill (0,8) circle[radius=.06cm];
\fill (1,8) circle[radius=.06cm];
\fill (2,8) circle[radius=.06cm];
\fill (4,8) circle[radius=.06cm];
\fill (5,8) circle[radius=.06cm];
\fill (6,8) circle[radius=.06cm];
\fill (9,8) circle[radius=.06cm];
\fill (10,8) circle[radius=.06cm];
\fill (11,8) circle[radius=.06cm];
\fill (3,9) circle[radius=.06cm];
\fill (4,9) circle[radius=.06cm];
\fill (5,9) circle[radius=.06cm];
\fill (6,9) circle[radius=.06cm];
\fill (7,9) circle[radius=.06cm];
\fill (10,9) circle[radius=.06cm];
\fill (11,9) circle[radius=.06cm];
\fill (13,9) circle[radius=.06cm];
\fill (14,9) circle[radius=.06cm];
\fill (0,10) circle[radius=.06cm];
\fill (1,10) circle[radius=.06cm];
\fill (3,10) circle[radius=.06cm];
\fill (4,10) circle[radius=.06cm];
\fill (5,10) circle[radius=.06cm];
\fill (6,10) circle[radius=.06cm];
\fill (9,10) circle[radius=.06cm];
\fill (12,10) circle[radius=.06cm];
\fill (14,10) circle[radius=.06cm];
\fill (1,11) circle[radius=.06cm];
\fill (2,11) circle[radius=.06cm];
\fill (3,11) circle[radius=.06cm];
\fill (4,11) circle[radius=.06cm];
\fill (5,11) circle[radius=.06cm];
\fill (7,11) circle[radius=.06cm];
\fill (10,11) circle[radius=.06cm];
\fill (12,11) circle[radius=.06cm];
\fill (13,11) circle[radius=.06cm];
\fill (2,12) circle[radius=.06cm];
\fill (5,12) circle[radius=.06cm];
\fill (6,12) circle[radius=.06cm];
\fill (8,12) circle[radius=.06cm];
\fill (9,12) circle[radius=.06cm];
\fill (10,12) circle[radius=.06cm];
\fill (12,12) circle[radius=.06cm];
\fill (13,12) circle[radius=.06cm];
\fill (14,12) circle[radius=.06cm];
\end{tikzpicture}
\caption{The $114$ occupied intersections of~\eqref{eq:witness}. Filled circles denote ones; open
circles denote zeros. Every three rows have at most three filled columns in common.
The construction is due to Rosero~\cite{rosero}.}
\end{figure}

\clearpage
\section{Smaller matrices and column neighborhoods}
We use the following bounds, denoted by $Z(d)$:
\begin{equation}
\begin{array}{c|rrrrrrrrrrrrrr}
d&0&1&2&3&4&5&6&7&8&9&10&11&12&13\\\hline
Z(d)&0&14&28&30&36&44&50&56&64&70&77&84&91&98
\end{array}.\label{eq:z}
\end{equation}
Thus $z(d,14;3,3)\leq Z(d)$. For $6\leq d\leq13$ these are the bounds in Table~4 of Collins, Riasanovsky,
Wallace, and Radziszowski~\cite{collins}. The same table states uniqueness, up to equivalence, of the $8\times14$
matrix with $64$ ones and no all-one $3\times3$ submatrix.

For completeness, the smaller values in~\eqref{eq:z} follow from elementary counting. If $q_1,\ldots,q_{14}$ are
column degrees of a $d\times14$ matrix avoiding an all-one $3\times3$ submatrix, then
\begin{equation}
\sum_{j=1}^{14}\binom{q_j}{3}\leq2\binom{d}{3}.\label{eq:count}
\end{equation}
For $d=0,1,2$ the area bound suffices. For $d=3$, at most two columns have degree three, giving
at most $30$ ones. For $d=4$, the inequality $q\leq2+\binom q3$ for $0\leq q\leq4$ gives at most $28+8=36$
ones. For $d=5$, use $3q\leq8+\binom q3$ for $0\leq q\leq5$ to obtain $3\sum q_j\leq112+20=132$.

We next describe the unique $64$-one matrix. Index its rows by $\Z/8\Z$. Its first eight columns
have zero sets
\begin{equation}
\{i,i+1,i+3\},\qquad i\in\Z/8\Z.\label{eq:zeros}
\end{equation}
Its other six columns have one sets
\begin{equation}
\{a,a+4,b,b+4\},\qquad0\leq a<b\leq3.\label{eq:ones}
\end{equation}
Call the resulting matrix $G$. Its first eight columns have weight five and its last six have weight
four, so $|G|=64$. Each row has weight eight. Intersecting its $56$ triples of row supports verifies
that it avoids an all-one $3\times3$ submatrix. By the cited uniqueness theorem, every $64$-one $8\times14$
matrix with this property is equivalent to $G$. Alternatively, the fact that all its row degrees must
be eight follows from $Z(7)=56$: deletion of any row leaves at most $56$ ones.

\begin{lemma}[Column-neighborhood reduction]\label{lem:column}
Let $A$ be a $13\times15$ matrix satisfying~\eqref{eq:avoid}. Choose
a column $c$ and any $k$ rows whose entries in column $c$ are one. On deleting column $c$ from these
rows, the resulting $k\times14$ matrix contains no all-one $3\times3$ submatrix.
\end{lemma}
\begin{proof}
Three rows and three columns of ones in the smaller matrix, together with column $c$, would
give three rows and four columns of ones in $A$.
\end{proof}
When $k=8$, write the smaller matrix as $B$. After permuting columns, the eight corresponding
rows of $A$ form $(B\mid\mathbf1)$, obtained by adjoining an all-one column. The other five rows of $A$ are
unrestricted in this last column. In particular, every extension search below allows both possible
entries there.

\section{The 63-one classification}
Call an avoiding matrix \emph{maximal} if changing any zero to one creates an all-one $3\times3$ submatrix.
If $B$ is $8\times14$, $|B|=63$, and $B$ avoids this submatrix, deleting a row shows that every row degree
is at least $63-56=7$. Its degree sequence is therefore obtained by adding a partition of seven to
$(7^8)$. There are fifteen possibilities, listed in Table~\ref{tab:classes}.

If the degree sequence is $(8^7,7)$ and $B$ is not maximal, adding one permissible entry gives a
matrix equivalent to $G$. Thus $B$ is equivalent to a one-entry deletion of $G$. Every other degree
sequence has an entry greater than eight. No matrix with such a sequence can be extended to $64$
ones, since all rows in a $64$-one avoiding matrix have degree eight. Such a matrix is automatically
maximal.

\clearpage
\begin{lemma}[Finite classification]\label{lem:classification}
Up to equivalence, the maximal $8\times14$ matrices with $63$ ones
and no all-one $3\times3$ submatrix are exactly the seventeen matrices $B_1,\ldots,B_{17}$ in Appendix~A.
Their degree sequences and class counts are given in Table~\ref{tab:classes}.
\end{lemma}

\begin{table}[h]
\caption{The complete maximal $63$-one classification. The last column counts
distinct labeled forms satisfying both lexicographic orders specified in the proof.}\label{tab:classes}
\centering
\begin{tabular}{lrr}\toprule
Row degrees&Equivalence classes&Ordered forms\\\midrule
$(8^7,7)$&10&1521\\
$(9,8^5,7^2)$&2&37\\
$(9^2,8^3,7^3)$&3&14\\
$(10,8^4,7^3)$&1&9\\
$(9^3,8,7^4)$&0&0\\
$(10,9,8^2,7^4)$&0&0\\
$(10,9^2,7^5)$&1&4\\
$(11,8^3,7^4)$&0&0\\
$(10^2,8,7^5)$&0&0\\
$(11,9,8,7^5)$&0&0\\
$(11,10,7^6)$&0&0\\
$(12,8^2,7^5)$&0&0\\
$(12,9,7^6)$&0&0\\
$(13,8,7^6)$&0&0\\
$(14,7^7)$&0&0\\\midrule
Total&17&1585\\\bottomrule
\end{tabular}
\end{table}

\emph{Finite verification of Lemma~\ref{lem:classification}.}
Here are the exact constraints and the completeness argument
used for the classification. Fix a nonincreasing degree sequence $p=(p_1,\ldots,p_8)$ in Table~\ref{tab:classes}. A
candidate is a binary array $x=(x_{ic})$ satisfying
\begin{align}
\sum_{c=1}^{14}x_{ic}&=p_i &&(1\leq i\leq8),\label{eq:rowdegree}\\
\sum_{i\in I,\,c\in J}x_{ic}&\leq8
&&(I\in\subsets{[8]}3,\ J\in\subsets{[14]}3).\label{eq:binary}
\end{align}
Require columns to be nonincreasing in lexicographic order, and impose the same order on rows
within each group of equal row degrees. These restrictions preserve at least one representative
of every equivalence class: a lexicographically greatest row-major array in the finite permutation
orbit satisfies both orders.

For $p=(8^7,7)$, also require every zero in row eight to be blocked. Explicitly, whenever $x_{8c}=0$,
there must be distinct $i,j\in[7]$ such that
\begin{equation}
x_{ic}=x_{jc}=1,\qquad\sum_{q=1}^{14}x_{8q}x_{iq}x_{jq}\geq2.\label{eq:block}
\end{equation}
This is exactly the condition that adding the entry $(8,c)$ creates an all-one $3\times3$ submatrix. A
zero in any other row cannot be added, since the resulting $64$-one matrix would have a row of
degree nine. Thus~\eqref{eq:block} is equivalent to maximality here.

\clearpage
The constraints were checked as finite Boolean systems. To specify their encoding without a
cardinality convention, an exact row degree $p_i$ is expressed by
\[
\bigvee_{c\in S}\neg x_{ic}\quad(|S|=p_i+1),\qquad
\bigvee_{c\in T}x_{ic}\quad(|T|=15-p_i).
\]
For~\eqref{eq:binary}, use the disjunction of the nine negated entries for each $I,J$. Lexicographic comparisons
use prefix-equality variables. Condition~\eqref{eq:block} uses indicators for the three-entry products and for
the choice of the pair $i,j$; the indicated sum is required to be at least two.

For each displayed representative, permute rows within equal-degree groups, sort the columns,
and retain the forms whose rows also have the required order. Excluding every such form is
expressed by the clause
\[
\bigvee_{i,c}\ell_{ic},\qquad
\ell_{ic}=\begin{cases}
x_{ic},&\text{the excluded entry is }0,\\
\neg x_{ic},&\text{the excluded entry is }1.
\end{cases}
\]
The fifteen resulting residual systems are all unsatisfiable. This finite calculation was certified
by propositional refutations, checked against the above constraints. Direct checks of the representatives
give~\eqref{eq:rowdegree}, \eqref{eq:binary}, maximality, and disjoint orbits. The ordered-form counts are those in
Table~\ref{tab:classes}. Since any missing class would supply a satisfying assignment of a residual system, none
is omitted.\hfill$\square$

\section{Five-row extensions}
For an $8\times14$ avoiding matrix $B$, put $b_i=B_i\cup\{15\}$, where $B_i\subseteq[14]$ is its $i$th row support.
Define
\begin{equation}
\mathcal V(B)=\{v\subseteq[15]:|v\cap b_i\cap b_j|\leq3\text{ for all }i<j\}.\label{eq:extensions}
\end{equation}
This set is determined by testing the $2^{15}$ subsets of $[15]$. Let $M(B)=\max_{v\in\mathcal V(B)}|v|$ and $T(B)=
115-(|B|+8)$. Any five-row extension with at least $115$ ones requires five members of $\mathcal V(B)$ with
total weight at least $T(B)$. A member of weight below $T(B)-4M(B)$ cannot occur in such an
extension and may be deleted from the list.

Order the remaining list as $v_1,\ldots,v_L$ in nonincreasing weight, breaking ties by the binary word.
The following recursion specifies the complete extension test. Its state consists of a list $S$ of chosen
new rows, a smallest permitted index $q$, and the current weight $w=\sum_{u\in S}|u|$. Put $h=5-|S|$.
\begin{enumerate}
\item[(i)] If $h=0$, accept precisely when $w\geq T(B)$.
\item[(ii)] For each $j\geq q$, stop the loop if $w+h|v_j|<T(B)$.
\item[(iii)] Otherwise, proceed with $v_j$ only if
\[
\begin{aligned}
|v_j\cap u\cap b_i|&\leq3&&(u\in S,\ 1\leq i\leq8),\\
|v_j\cap u\cap u'|&\leq3&&(u,u'\text{ from distinct positions of }S).
\end{aligned}
\]
Recurse at $(S\mathbin\Vert v_j,j,w+|v_j|)$.
\end{enumerate}
The same index $j$ is retained, so repeated new rows are allowed. They are rejected only if the actual
intersection conditions fail. The recursion accepts if one branch accepts and rejects otherwise.

\begin{lemma}[Complete extension test]\label{lem:extension}
The recursion accepts if and only if $(B\mid\mathbf1)$ extends by
five rows to a matrix satisfying~\eqref{eq:avoid} with at least $115$ ones.
\end{lemma}
\begin{proof}
Three old rows satisfy~\eqref{eq:avoid}, since their intersection in $B$ has size at most two. Two old rows
and one new row are checked by~\eqref{eq:extensions}. One old row and two new rows, and three new rows, are
exactly the two tests in step~(iii). Thus an accepted list gives a valid extension.

Conversely, order the five rows of any valid extension by their indices in the list. A row deleted
by the weight cutoff could not reach the target even if each of the other four rows had weight
\newpage
$M(B)$. At every state along the branch representing this extension, the remaining rows have
weight at most the current list entry. Hence the weight bound in step~(ii) cannot discard that
branch. The intersection tests also pass, so the branch accepts.
\end{proof}

\begin{lemma}[Dense neighborhoods do not extend]\label{lem:dense}
If $B$ is an $8\times14$ avoiding matrix with
$|B|\in\{63,64\}$, then $(B\mid\mathbf1)$ has no avoiding five-row extension with at least $115$ ones.
\end{lemma}
\begin{proof}[Finite verification]
If $|B|=64$, the uniqueness theorem gives $B\cong G$. If $|B|=63$, Section~4 gives
either a maximal representative $B_i$ or a one-entry deletion of $G$. Apply the complete recursion
above to these finite lists. Its output is rejection in all cases, as summarized in Table~\ref{tab:extensions}.

\begin{table}[h]
\caption{Exhaustive extension tests. All rows allow both values in the adjoined
column. The $64$ deletions are tested separately, without assuming they are inequivalent.}\label{tab:extensions}
\centering
\begin{tabular}{lrrr}\toprule
Base matrix or family&Bases tested&Target $T(B)$&Accepted\\\midrule
$G$&1&43&0\\
One-entry deletions of $G$&64&44&0\\
$B_1,\ldots,B_{10}$&10&44&0\\
$B_{11},B_{12}$&2&44&0\\
$B_{13},B_{14},B_{15}$&3&44&0\\
$B_{16}$&1&44&0\\
$B_{17}$&1&44&0\\\bottomrule
\end{tabular}
\end{table}

As a further description of the $64$-one case, the individual-row test gives $|v|\leq9$ when $15\notin v$,
with exactly four possibilities of weight nine, and $|v|\leq6$ when $15\in v$. Thus a row containing the
adjoined position would limit the total new weight to $6+4\cdot9=42$. With that position absent,
total weight at least $43$ requires five weight-nine rows, four weight-nine rows and a row of weight
at least seven, or three weight-nine rows and two weight-eight rows. Repetition of a weight-nine
row fails an intersection test, and the remaining cases are rejected by the same recursion.
\end{proof}

\begin{corollary}[Improved local bound]\label{cor:local}
Define
\begin{equation}
W(k)=\begin{cases}62,&k=8,\\Z(k),&k\neq8.\end{cases}\label{eq:w}
\end{equation}
In a $115$-one $13\times15$ matrix satisfying~\eqref{eq:avoid}, any $k$ rows incident with a fixed column contain at
most $W(k)$ ones outside that column.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:column} and~\eqref{eq:z} give the bound unless $k=8$. In that case the smaller matrix has at
most $64$ ones, and Lemma~\ref{lem:dense} excludes $63$ and $64$. This also applies to any eight-row subset of a
larger column neighborhood.
\end{proof}

\clearpage
\section{Global degree sequences}
Suppose a counterexample $A$ has exactly $115$ ones. Let its row degrees be $a_1,\ldots,a_{13}$ and its
column degrees $d_1,\ldots,d_{15}$. Then
\begin{align}
\sum_{i=1}^{13}a_i&=\sum_{j=1}^{15}d_j=115,\label{eq:sum}\\
\sum_{j=1}^{15}\binom{d_j}{3}&\leq3\binom{13}{3}=858,\label{eq:third}\\
\sum_{i=1}^{13}a_i(a_i-1)&\leq\sum_{j=1}^{15}W(d_j).\label{eq:moment}
\end{align}
Indeed, every triple of rows occurs in at most three column neighborhoods, proving~\eqref{eq:third}. For
each column $j$, Corollary~\ref{cor:local} gives
\[
\sum_{i:A_{ij}=1}(a_i-1)\leq W(d_j).
\]
Summing over columns gives~\eqref{eq:moment}.

At fixed sum $115$, the least possible row moment is
\begin{equation}
2\cdot8\cdot7+11\cdot9\cdot8=904.\label{eq:least}
\end{equation}
To see this, replacing two integer degrees $u<v-1$ by $u+1,v-1$ strictly decreases the sum of
$a(a-1)$. Hence the minimizing sequence has two eights and eleven nines.

\begin{lemma}[Finite list of degree pairs]\label{lem:pairs}
There are $750$ nondecreasing column-degree sequences
in $[0,13]^{15}$ satisfying~\eqref{eq:sum}, \eqref{eq:third}, and $\sum_j W(d_j)\geq904$. Together with all nondecreasing row-degree
sequences in $[0,15]^{13}$ satisfying~\eqref{eq:sum} and~\eqref{eq:moment}, they give exactly $6{,}019$ pairs. In these pairs, every
row degree lies in $[6,12]$ and every column degree in $[2,12]$.
\end{lemma}
\begin{proof}[Finite enumeration]
For a nondecreasing list of length $\ell$, remaining sum $s$, previous entry $b$, and
maximum permitted entry $D$, choose the next entry from
\begin{equation}
b\leq v\leq\min(D,\lfloor s/\ell\rfloor).\label{eq:enum}
\end{equation}
Recurse with $(\ell-1,s-v,v,D)$; discard a state if $s<\ell b$ or $s>\ell D$. Accept an empty list precisely
when $s=0$. For columns begin with $(15,115,0,13)$, accumulating $\binom v3$ and $W(v)$; discard as soon
as the former exceeds $858$, and require the latter to be at least $904$ at completion. For each
accepted column list, generate rows from $(13,115,0,15)$, accumulating $v(v-1)$ and discarding
whenever the sum exceeds the corresponding column bound. All accumulated moment costs are
nonnegative, so these prunings are valid. Evaluation gives the stated counts. The initial degree
domains include zero; the narrower ranges in the statement are outputs, not assumptions.
\end{proof}

\section{Neighborhood types and exact certificates}
Fix a pair of sequences in Lemma~\ref{lem:pairs}. Let $N_a$ be the number of rows of degree $a$ and $M_d$ the
number of columns of degree $d$. Write
\[
R=\{a:N_a>0\},\qquad D=\{d:M_d>0\}.
\]
These are sets of positive degrees by the finite enumeration.

\clearpage
\begin{table}[h]
\caption{Degree enumeration grouped by the value $C=\sum_j W(d_j)$.}\label{tab:degrees}
\centering
\begin{tabular}{rrrr}\toprule
$C$&Column sequences&Row sequences per column&Pairs\\\midrule
904&48&1&48\\905&41&1&41\\906&70&3&210\\907&64&3&192\\
908&93&5&465\\909&78&5&390\\910&98&8&784\\911&64&8&512\\
912&85&14&1190\\913&37&14&518\\914&43&21&903\\915&13&21&273\\
916&12&30&360\\917&3&30&90\\918&1&43&43\\\midrule
Total&750&&6019\\\bottomrule
\end{tabular}
\end{table}

\begin{definition}\label{def:types}
For $a\in R$, a \emph{row type} is an integer vector $t=(t_d)_{d\in D}$ satisfying
\begin{equation}
0\leq t_d\leq M_d,\qquad\sum_{d\in D}t_d=a,\qquad
\sum_{d\in D}t_d\binom{d-1}{2}\leq198.\label{eq:rowtype}
\end{equation}
Let $\mathcal T_a$ denote its finite set of possibilities. For $d\in D$, a \emph{column type} is an integer vector $u=
(u_a)_{a\in R}$ satisfying
\begin{equation}
0\leq u_a\leq N_a,\qquad\sum_{a\in R}u_a=d,\label{eq:coltype}
\end{equation}
with the following additional requirement. Sort the multiset containing $u_a$ copies of $a-1$ as
$w_1\geq\cdots\geq w_d$. Require
\begin{equation}
\sum_{i=1}^{k}w_i\leq W(k)\qquad(1\leq k\leq d).\label{eq:prefix}
\end{equation}
Let $\mathcal U_d$ denote the resulting finite set.
\end{definition}

\begin{lemma}\label{lem:types}
The neighborhood of every degree-$a$ row has a type in $\mathcal T_a$, and the neighborhood of
every degree-$d$ column has a type in $\mathcal U_d$.
\end{lemma}
\begin{proof}
For a fixed row, each pair of the other twelve rows shares at most three of its incident
columns. Thus
\[
\sum_{j:A_{ij}=1}\binom{d_j-1}{2}\leq3\binom{12}{2}=198,
\]
which gives~\eqref{eq:rowtype}; the availability constraints and degree sum are immediate. For a fixed column,
Corollary~\ref{cor:local} bounds the sum of $a_i-1$ over each $k$-element subset of its neighbors. The largest
such sum is the prefix of length $k$ in nonincreasing order. This is exactly~\eqref{eq:prefix}.
\end{proof}

\clearpage
Associate a nonnegative variable $Y_{a,t}$ with every $t\in\mathcal T_a$ and a nonnegative variable $Q_{d,u}$ with
every $u\in\mathcal U_d$. Counting vertices of each degree and counting incidences in two ways gives the
equations
\begin{align}
\sum_{t\in\mathcal T_a}Y_{a,t}&=N_a&&(a\in R),\label{eq:y}\\
\sum_{u\in\mathcal U_d}Q_{d,u}&=M_d&&(d\in D),\label{eq:q}\\
\sum_{t\in\mathcal T_a}t_dY_{a,t}-\sum_{u\in\mathcal U_d}u_aQ_{d,u}&=0&&(a\in R,\ d\in D).\label{eq:balance}
\end{align}
An actual matrix provides nonnegative integer values of these variables. It therefore provides a
nonnegative real solution as well.

\begin{lemma}[Certificate criterion]\label{lem:certificate}
Suppose numbers $\alpha_a,\beta_d,\gamma_{ad}$ satisfy
\begin{align}
\alpha_a+\sum_{d\in D}\gamma_{ad}t_d&\geq0&&(a\in R,\ t\in\mathcal T_a),\label{eq:dualrow}\\
\beta_d-\sum_{a\in R}\gamma_{ad}u_a&\geq0&&(d\in D,\ u\in\mathcal U_d),\label{eq:dualcol}\\
\sum_{a\in R}\alpha_aN_a+\sum_{d\in D}\beta_dM_d&<0.\label{eq:dualnegative}
\end{align}
Then~\eqref{eq:y}--\eqref{eq:balance} have no nonnegative solution.
\end{lemma}
\begin{proof}
Multiply~\eqref{eq:y}, \eqref{eq:q}, and~\eqref{eq:balance} by $\alpha_a$, $\beta_d$, and $\gamma_{ad}$, respectively, and add. The left side is
nonnegative by~\eqref{eq:dualrow} and~\eqref{eq:dualcol}, while the right side is negative by~\eqref{eq:dualnegative}.
\end{proof}

\begin{lemma}[Finite degree obstruction]\label{lem:obstruction}
For each of the $6{,}019$ degree pairs in Lemma~\ref{lem:pairs}, there
exist integer multipliers satisfying~\eqref{eq:dualrow}--\eqref{eq:dualnegative}.
\end{lemma}
\begin{proof}[Exact finite verification]
For each degree pair, the sets in Definition~\ref{def:types} are enumerated over their
stated integer boxes, retaining precisely the vectors that satisfy the displayed sums and prefix
bounds. Integer multipliers are then checked by evaluating the left sides of~\eqref{eq:dualrow} and~\eqref{eq:dualcol} for every
retained vector and the integer sum in~\eqref{eq:dualnegative}. All $6{,}019$ cases pass these tests. No approximate
inequality is used: the checked conditions are coefficientwise nonnegativity and a strictly negative
integer. The largest absolute multiplier in these certificates is $3334$. Table~\ref{tab:support} records their support
sizes.
\begin{table}[h]
\caption{Exact dual certificates, grouped by number of nonzero multipliers.}\label{tab:support}
\centering
\begin{tabular}{lrrrrrrr}\toprule
Support size&1&2&3--7&8--12&13--19&20--29&30--38\\\midrule
Cases&3758&535&311&448&630&285&52\\\bottomrule
\end{tabular}
\end{table}
\newpage
Here is a nontrivial example with all its multipliers displayed. Take
\[
(a_i)=(8^5,9^5,10^3),\qquad(d_j)=(6^5,7^2,8,9^7).
\]
In increasing degree order, let
\begin{equation}\label{eq:example}
\begin{aligned}
(\alpha_8,\alpha_9,\alpha_{10})&=(6,0,-3),\\
(\beta_6,\beta_7,\beta_8,\beta_9)&=(0,0,-2,-3),\\
(\gamma_{ad})_{a\in R,d\in D}&=\begin{pmatrix}0&0&-1&-1\\0&0&0&0\\0&0&1&1\end{pmatrix}.
\end{aligned}
\end{equation}
The nonnegative coefficients can also be seen directly. For a degree-eight row, seven neighbors
of degrees eight or nine would contribute at least $21+6\cdot28+10=199$ to~\eqref{eq:rowtype}, since only one
degree-eight column is available. Thus $t_8+t_9\leq6$, as required by its coefficient $6-t_8-t_9$. A
degree-ten row has at most seven neighbors of degrees six or seven, so $t_8+t_9\geq3$, as required by
its coefficient $-3+t_8+t_9$. Degree-nine rows have coefficient zero.

For a degree-eight column, the full prefix bound gives $64-u_8+u_{10}\leq62$, so its coefficient
$-2+u_8-u_{10}$ is nonnegative. For a degree-nine column, $u_8=0$ would make its largest eight
weights at least $64$, which is impossible. The smallest weight is therefore seven, and the
eight-element prefix bound gives $65-u_8+u_{10}\leq62$. Hence its coefficient $-3+u_8-u_{10}$ is nonnegative.
Degree-six and degree-seven columns have coefficient zero. Finally, the right side is
\[
6\cdot5-3\cdot3-2\cdot1-3\cdot7=-2.
\]
Thus even this degree pair cannot occur. The same finite coefficient test, with the corresponding
integer multipliers, excludes each of the enumerated pairs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~2 gives the lower bound $114$. Suppose an avoiding $13\times15$ matrix
had at least $115$ ones. Delete ones, if needed, to obtain exactly $115$; deleting ones cannot create
a forbidden submatrix. Corollary~\ref{cor:local} then applies, so its degree sequences belong to the list in
Lemma~\ref{lem:pairs}. By Lemma~\ref{lem:types}, the matrix gives a nonnegative solution of~\eqref{eq:y}--\eqref{eq:balance}. Lemma~\ref{lem:obstruction}
and the certificate criterion rule out such a solution. This contradiction proves the upper bound
$114$.
\end{proof}

\clearpage
\section*{Computational proof files}\label{sec:archive}
The complete computational material for the upper bound is publicly available in
\href{https://github.com/JENW1N/zarankiewicz-13x15-certificates/releases/tag/v1}{computational proof archive, release v1}.
The corresponding
\href{https://github.com/JENW1N/zarankiewicz-13x15-certificates/tree/10385847932cd2b61e25cb4e7d039633d108455b/computational-proof-v1}{version-specific source tree}
is fixed at commit \texttt{10385847932cd2b61e25cb4e7d039633d108455b}.
The archive includes all fifteen residual SAT inputs and their complete DRAT
refutations, the five-row extension inputs and outputs for all $82$ bases in
Table~\ref{tab:extensions}, and all $6{,}019$ integer dual certificates together with their
degree sequences. It also supplies the input generators, exact verification
scripts, dependency versions, and checking instructions.

These files were regenerated on November 16, 2026 from the constraints and
representatives displayed in this paper and the integer certificate data in the
supplied companion Lean file. The regeneration reproduces the $1{,}585$ ordered
forms in Table~\ref{tab:classes}, all fifteen unsatisfiable residual systems, all $82$
rejected extension tests, and the degree and certificate counts in
Tables~\ref{tab:degrees} and~\ref{tab:support}. Each DRAT refutation was independently checked
with \texttt{drat-trim}. The dual certificates were checked with exact Python
integer arithmetic over every admissible type.

The archive's \texttt{README.md} gives a single verification command that checks
file hashes, regenerates the SAT inputs, checks the refutations, reruns the
extension searches, and verifies every dual certificate. The included companion
\texttt{Zarankiewicz1315.lean} retains its supplied toolchain and dependency
information. The recorded archive checks concern the computational components
listed above. The release ZIP has SHA-256
\begin{center}\small\path{07f3d6338b4597eb65bba0bd688fc29bf2919a91647d594ff2f8eff1b39979ff}.\end{center}

\section*{Acknowledgment of AI assistance}
OpenAI Codex was used for mathematical exploration, finite-case verification, and preparation
of this manuscript.

\clearpage
\appendix
\section{The seventeen maximal representatives}
The matrices below are the representatives in Lemma~\ref{lem:classification}. Each displayed binary string is one
row, with columns read from left to right. The labels correspond to the families in Table~\ref{tab:extensions}. These
matrices are used only as $8\times14$ bases; the all-one fifteenth column is adjoined when applying the
extension test.

\medskip
\begingroup\scriptsize\setlength{\arraycolsep}{1pt}\renewcommand{\arraystretch}{.9}
\noindent
\smallmatrixblock{B_{1}}{11111111000000}{11111000111000}{11000110110110}{10100101101101}{10010011011011}{01001101011110}{00011110101011}{00110001110101}
\smallmatrixblock{B_{2}}{11111111000000}{11110000111100}{11001110100011}{11000001011111}{00111100011011}{00101011110110}{00010111101101}{10011001110001}
\smallmatrixblock{B_{3}}{11111111000000}{11110000111100}{11001100110011}{10100011101011}{01011010010111}{00111101100110}{00000111111101}{01100110001110}
\smallmatrixblock{B_{4}}{11111111000000}{11110000111100}{11001100110011}{10100011101011}{01101010010111}{00111101100110}{00000111111101}{10010110011010}
\smallmatrixblock{B_{5}}{11111111000000}{11110000111100}{11001100110011}{10100011101011}{01101010010111}{00111101100110}{00000111111101}{10010110001110}
\par\medskip\noindent
\smallmatrixblock{B_{6}}{11111111000000}{11110000111100}{11001000111011}{10101110100110}{01000111010111}{00110101101011}{00011011011101}{01101001001110}
\smallmatrixblock{B_{7}}{11111111000000}{11110000111100}{11001100110011}{11000011001111}{00111010101011}{00110101010111}{00001111111100}{10100110100110}
\smallmatrixblock{B_{8}}{11111111000000}{11110000111100}{11001100110011}{10001011101110}{01000111011101}{00111010011011}{00110101100111}{10100110010110}
\smallmatrixblock{B_{9}}{11111111000000}{11110000111100}{11001100110011}{10001011101110}{01100011011011}{00110110100111}{00011101011101}{01011010101001}
\smallmatrixblock{B_{10}}{11111111000000}{11110000111100}{11001100110011}{11000011001111}{00111100001111}{00110011110011}{00001111111100}{10101010101010}
\par\medskip\noindent
\smallmatrixblock{B_{11}}{11111111100000}{11110000011110}{11001110011001}{10101001010111}{01100101101101}{00111010101011}{01010011010011}{00011101011100}
\smallmatrixblock{B_{12}}{11111111100000}{11111000011100}{11000111011010}{10100100110111}{01010010101111}{00011101111001}{00110011010011}{00101110001101}
\smallmatrixblock{B_{13}}{11111111100000}{11111000011110}{11000110011101}{10100101110011}{01010011101011}{00101011010101}{00011101001101}{00001110111010}
\smallmatrixblock{B_{14}}{11111111100000}{11111000011110}{11000111011100}{00110110011011}{00101101110101}{10010100100111}{01001010110011}{00011011001101}
\smallmatrixblock{B_{15}}{11111111100000}{11111000011110}{11000111011100}{00110110011011}{00101101110101}{10010100100111}{10001010110011}{00011011001101}
\par\medskip\noindent
\smallmatrixblock{B_{16}}{11111111110000}{11111000001110}{11000111001101}{00110100111101}{00001011111110}{10100010101011}{10010001100111}{01010001011011}
\smallmatrixblock{B_{17}}{11111111110000}{11111100001110}{11000011111110}{00110011001101}{00101010101011}{00100101100111}{00011010010111}{00010101011011}
\endgroup
\end{document}